\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{booktabs,graphicx,xcolor}
\usepackage{microtype}
\definecolor{teal}{gray}{.04}
\definecolor{ink}{gray}{0}
\definecolor{rust}{gray}{.5}
\usepackage[unicode,colorlinks=true,citecolor=teal,linkcolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Kevin Cui}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\newcommand{\Div}{\operatorname{div}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\spn}{\operatorname{span}}

\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\cv}{\operatorname{CV}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\wt}{\widetilde}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\maintitle}[2]{\noindent{\color{teal}\sffamily\bfseries\footnotesize #1}\par
  \vspace{2.5mm}{\raggedright\color{ink}\LARGE\bfseries #2\par}
  \vspace{2.3mm}\noindent{\large Kevin Cui\par}
  \vspace{3.3mm}{\color{teal}\hrule height .85pt}\vspace{3.4mm}}
\newenvironment{summary}{\small\noindent{\sffamily\bfseries\color{ink}Abstract.\ }\ignorespaces}{\par\vspace{2mm}}
\allowdisplaybreaks[1]

\newcommand{\bb}{\mathcal B}
\newcommand{\mQ}{\mathcal Q}
\newcommand{\iz}{\mathcal I}

\hypersetup{pdftitle={Prescribing the full set of zero heights of a polynomial zero-cycle}}
\begin{document}
\maintitle{INVERSE PROBLEMS ON FINITE COVERS \quad / \quad I}
{Prescribing the full set of zero heights\\[2pt] of a polynomial zero-cycle}
\begin{summary}
Fix a complex polynomial $f$ and two distinct local inverses. We ask for the least degree of $g$ that realizes a prescribed finite set as the complete set of regular zero heights of the difference of $g$ on the two inverses, allowing analytic continuation. For every fixed Morse polynomial of degree $d\ge5$, the worst cost for $s\ge1$ heights is $ds-1$. We classify all minimizers for general targets. Without any genericity condition on $f$, the worst cost eventually increases by a fixed integer per target. We compute the integer from the polynomial decomposition of $f$ and give an exact formula from the size of the smallest block containing the pair. The proof uses independent motion of zero divisors and a restriction on the intermediate fields that can act on differences of inverse branches. On general finite covers, the corresponding costs have eventually periodic first differences. A quartic with a four-term cycle exhibits genuine period three.
\end{summary}
\section{The inverse degree problem}
For a polynomial $f\in\C[x]$ of degree $d\ge2$, put $U_f=\C\setminus\cv(f)$, where $\cv(f)$ denotes the finite critical values. Choose two distinct points $x_0,y_0$ in one regular fiber. Write $\Gamma_t$ for the orbit of this pair in $f^{-1}(t)$ under continuation along all paths to $t$ in $U_f$. Orientations do not affect the set
\[
 Z(g)=\{t\in U_f:\ g(x)=g(y)\ \text{for some }(x,y)\in\Gamma_t\}.
\]
Here and throughout, zero heights are counted once. All coefficients are complex unless explicitly specified. For a finite $S\subset U_f$ let
\[
 c(S)=\min_{Z(g)=S}\deg g,\qquad a_s=\max_{|S|=s}c(S).
\]
The equality defining $c(S)$ is essential. The easier requirement $S\subseteq Z(g)$ allows additional solutions elsewhere. We keep $f$ and the orbit fixed as $s$ varies. We have $a_0=1$, by $g=x$. For every $S$ the polynomial $x\prod_{\alpha\in S}(f(x)-\alpha)$ gives the rough bound $a_s\le ds+1$.

Zero-dimensional Abelian integrals and their direct zero counts have been studied by Gavrilov and Movasati \cite{GM} and by Bravo, Marde\v{s}i\'c, Novikov and Pontigo-Herrera \cite{BMNP}. Here we prescribe the entire projected zero set and minimize a degree. A quadratic observation can have many collision heights, yet a prescribed singleton can require degree $d-1$.

We say that a statement holds for \emph{general targets} if it holds on a nonempty Zariski open subset of the space of ordered, pairwise distinct heights in $U_f$. We may always intersect its finitely many permutations. We call $f$ Morse if its finite critical points are simple with pairwise distinct images.

\begin{theorem}[Morse phases]\label{th:morse}
For every fixed Morse $f$ of degree $d\ge5$ and $s\ge1$,
\[
 c(S)=a_s=ds-1 \qquad\text{for general }S,\quad |S|=s .
\]
For these $S$, put $P_S(t)=\prod_{\alpha\in S}(t-\alpha)$. All minimizers have the form
\begin{equation}\label{eq:minimizers}
 g(x)=\lambda\,\frac{P_S(f(x))}{x-a}+D(f(x)),\qquad
 f(a)\in S,\quad\lambda\in\C^\times,\quad \deg D\le s-1 .
\end{equation}
Modulo nonzero scaling and addition of a polynomial in $f$, there are exactly $ds$ such minimizers. Formula \eqref{eq:minimizers} realizes \emph{every} $S$ of size $s$.
\end{theorem}

Here is the statement for arbitrary $f$. Take a decomposition
\begin{equation}\label{eq:block}
 f=A\circ P,\quad P(x_0)=P(y_0),\quad b=\deg P\ \text{minimal}.
\end{equation}
The trivial choice $P=f$ is allowed. The integer $b$ is the size of the smallest monodromy block containing the pair, and $P$ is unique up to an affine change on the left. These facts are proved below. Write $T_j$ for the polynomial with $T_j(\cos\theta)=\cos(j\theta)$, and $p_Q$ for the least prime divisor of $Q>1$. Define
\[
 \mQ=\{Q\ge4:\ Q\text{ composite},\ P=B\circ h,\ \deg B=Q,\
 B\sim x^Q\text{ or }T_Q\},
\]
where $\sim$ allows invertible affine changes on both sides. Put $L_e(s)=es-e^2+3e-1$ and interpret the minimum over an empty set as $+\infty$.

\begin{theorem}[The cost for arbitrary phases]\label{th:main}
For any $f$ and any fixed pair, $c(S)=a_s$ for general targets of size $s$. For every $s\ge b-2$,
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 a_s=\min\left\{a_{b-2}+b(s-b+2),\
               \min_{Q\in\mQ}\frac bQ\,L_{p_Q}(s)\right\}.}
\end{equation}
If $\mQ\ne\varnothing$, choose $Q_*\in\mQ$ maximizing $Q/p_Q$, breaking ties by the larger $p_Q$. Then
\[
 a_s=\frac b{Q_*}L_{p_{Q_*}}(s)\qquad (s\ge2b-5).
\]
In particular the eventual first difference is an integer divisor of $b$. If $\mQ$ is empty it is $b$ itself.
\end{theorem}

The smaller cost $a_{b-2}$ in \eqref{eq:main} uses the original $f$ and its excluded heights. When $P$ is affinely equivalent to a power or a Chebyshev polynomial, all costs can be read off immediately.

\begin{corollary}\label{cor:pure}
For such a $P$ and every $s\ge0$,
\[
 a_s=1+s+\min\{(b-1)(s-b+2)_+,\ (p_b-1)(s-p_b+2)_+\},
 \qquad v_+=\max(v,0).
\]
\end{corollary}

Theorems \ref{th:morse} and \ref{th:main} have a common first step. For a prescribed \emph{complete} zero set, equality of divisors determines a function up to scale. Moving one target at a time produces a product of spaces of functions. Only finitely many factors can enlarge the span. A polynomial zero-cycle imposes strong restrictions on the remaining factors, which are controlled by an intermediate field.

\begin{figure}[ht]
 \centering
 \includegraphics[width=.98\linewidth]{costs.pdf}
 \caption{Worst inverse degrees. Left, two sextics with a simple cycle, using adjacent branches for the power. Right, two observations on $x^4+x$. The four-term observation is treated in Section~\ref{sec:q4}.}
 \label{fig:costs}
\end{figure}

\paragraph{Context.}
The divided difference curve in \cite[Theorem 1]{GM} and the multivalued convention in \cite[Section 1]{BMNP} are essential antecedents. The sharp direct bound for simple cycles in \cite[Theorem 6.5]{BMNP} already implies that a nonzero quadratic observation has at most one regular zero height for a cubic or quartic. We give the elementary calculation, including the low-degree inverse consequences, in Section~\ref{sec:two}. Our field-stabilizer argument is related to linear versions of Kneser's theorem \cite{HLX}. Our bound on the number of increasing factors follows also from \cite[Theorem 2.4]{HLX}. We include the short argument that suffices here. The group-theoretic input on rational invariant subspaces is due to Pakovich and Muzychuk \cite{PM}. The cyclic and dihedral polynomial classification is classical \cite{ZM}.

\section{Moving complete zero divisors}\label{sec:motion}
Let $\tau:Y\to\PP^1_t$ be a finite morphism from a smooth connected projective complex curve. Remove a finite set of heights including infinity and all branch values, writing $U$ for the remainder. Write $\iz=\tau^{-1}(\infty)$, $p=|\iz|$ and $D_\infty=\sum_{P\in\iz}[P]$. For a nonzero rational function $w$ with poles only on $\iz$, use the convention
\[
 Z_\tau(w)=\{\alpha\in U:\ w(P)=0\text{ for some }\tau(P)=\alpha\}.
\]
An allowed space of cost at most $n$ will be a complex linear subspace $E_n$ of $\mathcal L(nD_\infty)$. Thus $\Div w+nD_\infty$ is effective of degree $pn$ for $0\ne w\in E_n$. The points of $\iz$ are given the same pole budget even if $\tau$ has different ramification indices there.

\begin{lemma}[Finite allocations]\label{lem:alloc}
For fixed $n,s$, realizable ordered $s$-tuples of distinct heights form a relatively closed algebraic set. If dense, there is one allocation of the orders in $\Div w+nD_\infty$ that works on the whole space of fully labelled tuples in a chosen connected Galois closure. A working allocation specifies a unique line in $E_n$. The line admits local holomorphic representatives as the targets vary.
\end{lemma}

\begin{proof}
Let $X$ be the smooth projective curve of a Galois closure of $\tau$. Over $U$ one point of $X$ labels all points in the corresponding fiber of $Y$. More explicitly, the distinct morphisms $X\to Y$ over the base, say $\rho_1,\dots,\rho_M$, evaluate at that point to give the $M=\deg\tau$ distinct lifts. For $P_i\in X$ above the prescribed $\alpha_i$, the only possible effective divisors are
\begin{equation}\label{eq:allocation}
 D_*+\sum_{i=1}^s D_i(P_i),\qquad
 D_i(P)=\sum_{j=1}^M m_{ij}[\rho_j(P)].
\end{equation}
Here $m_{ij}$ are nonnegative integers, every row sum is positive, and $D_*$ is effective and supported over the fixed excluded heights. The total degree is $pn$, so there are only finitely many possibilities.

For a given allocation, asking that $\Div w+nD_\infty$ dominate \eqref{eq:allocation} gives homogeneous linear equations on $w$. Use Taylor jets after clearing the allowed pole at a fixed point. At moving points one may use $t-\alpha_i$ as local parameter, so the matrix entries are regular on the labelled space. A nonzero solution is a closed rank condition. The equal total degrees imply equality of divisors, which excludes every extra zero and makes the ratio of any two solutions constant.

The labelled space is a nonempty open subset of $X^s$, hence irreducible. Its projection to the height tuples is finite and surjective. A proper closed subset has a proper closed image, by dimension. The finite list of allocations now proves the claims, including the uniqueness of the line. Local representatives follow by normalizing a nonzero minor.
\end{proof}

In particular, when there is a uniform finite cost for every target tuple of size $s$, the least such cost is the cost for general targets. In algebraic data this also gives a finite test by taking the appropriate minors on the labelled parameter space. The number of allocations can be large.

\subsection{A product space}
Suppose $E_n=V\cap\mathcal L(nD_\infty)$, where $V$ is a vector subspace of $L=\C(Y)$ over an intermediate field
\[
 \C(t)\subseteq K\subseteq L .
\]
Fix an allocation that works everywhere. Choose a reference tuple $P^0$ with representative $w_0$. For each $i$ and $P\in X$ there is a function $r_i(P)$ on $Y$, unique up to a scalar, with
\begin{equation}\label{eq:rat}
 \Div r_i(P)=D_i(P)-D_i(P_i^0).
\end{equation}
Indeed, moving just the $i$th target and dividing by $w_0$ proves this outside a finite set. To pass to any exceptional $P$, take a projective limit in the finite-dimensional space $\mathcal L(D_i(P_i^0))$. Locally clear the common pole allowance. By the argument principle in disjoint small disks, zeros that coalesce contribute at least the sum of their orders. Equality of total degrees excludes further changes. This proves \eqref{eq:rat}, including at points above infinity.

Set
\[
 A_i=\spn_K\{r_i(P):P\in X\},\quad
 R=\spn_K(A_1\cdots A_s),\quad
 F=\{v\in L:vR\subseteq R\},
\]
where the product denotes all choices of one factor in each space. Empty products span $K$.

\begin{lemma}[Independent motion]\label{lem:field}
We have $w_0R\subseteq V$. The stabilizer $F$ is an intermediate field containing $K$, with $F\subseteq R$. At most $\dim_F R-1$ indices have $A_i\not\subseteq F$.
\end{lemma}

\begin{proof}
Each $A_i$ contains $1$. For independent admissible $P_i$ the product $w_0\prod_i r_i(P_i)$ has the divisor of the corresponding solution, so belongs to $V$. The same holds at all limits. Indeed, all such products lie in a fixed finite-dimensional complex space allowing the sum of the individual pole budgets. The intersection with $V$ is closed there. Now take the $K$-span.

Every nonzero element of $F$ acts injectively and hence bijectively on the finite-dimensional $K$-space $R$. Its inverse belongs to $F$. The remaining field properties and $F\subseteq R$ follow directly. Consider the successive $F$-spans of the partial products, beginning with $F$ and ending at $R$. They are nested. If adding $A_i$ gives no increase, every element of $A_i$ preserves the preceding space by multiplication. It therefore preserves the final space by commutativity. Thus $A_i\subseteq F$ whenever the dimension fails to increase.
\end{proof}

We call an index with $A_i\subseteq F$ removable. Starting from any ordinary tuple with the given allocation, such a target may be moved to infinity by multiplying by $r_i(Q)/r_i(P_i)$ for $Q$ over infinity. The result remains in $w_0R$, has lost precisely that target, and has gained the effective divisor $D_i(Q)$ over infinity. The reverse operation can place a fresh target using the same multiplicities. It is important to recompute the pole budget after each operation. The entire space $w_0R$ generally has no uniform pole bound.

\subsection{A general periodicity theorem}\label{sec:general}
Suppose in this subsection that $Y=X$, $\tau$ is Galois with group $G$ of order $N$ and $K=\C(t)$. Assume that $V$ contains a function with no finite poles and no zeros over $U$. Denote by $a_s(V)$ the least uniform pole budget for all $s$-element targets. It is finite by multiplication by polynomials in $t$.

For a nonzero nonnegative integral vector $m=(m_\gamma)_{\gamma\in G}$, set
\[
 D_m(P)=\sum_{\gamma\in G}m_\gamma[\gamma P],\qquad |m|=\sum_\gamma m_\gamma .
\]
Call $m$ movable if $D_m(P)-D_m(Q)$ is principal for every $P,Q$. Let $K_m$ be the field over $K$ generated by functions with these divisors. Constants cause no ambiguity. Define
\begin{equation}\label{eq:r}
 r=\min\{|m|:\ m\text{ movable},\ hK_m\subseteq V
 \text{ for some admissible }h\text{ with }Z_\tau(h)=\varnothing\}.
\end{equation}
Here admissible means nonzero with no finite poles. The all-ones vector gives $K_m=K$, so $1\le r\le N$.

\begin{theorem}[Finite Galois covers]\label{th:general}
In these hypotheses $a_{s+p}(V)=a_s(V)+r$ for all sufficiently large $s$. Both $p$ and $r$ count points with the conventions above. There is no assertion of minimal period.
\end{theorem}
\begin{proof}
Fix a minimizing $m,h$ in \eqref{eq:r} and let $n_0$ be the cost of $h$. The identity
\begin{equation}\label{eq:bal}
 \sum_{Q\in\iz}D_m(Q)=rD_\infty
\end{equation}
holds since each $\gamma$ permutes $\iz$. Use one point of $\iz$ as a source for each of $p$ new targets. The product of the $p$ corresponding ratios increases the pole budget by $r$. For fewer targets take distinct sources, increasing it by at most $r$. Repetition gives $a_s(V)\le n_0+r\lceil s/p\rceil$.

At the optimal budget take an allocation from Lemma~\ref{lem:alloc} working on the whole labelled space. Every row $m_i$ is movable by \eqref{eq:rat}. Move all targets to points over infinity via the product representation, giving $h_*\in w_0R$ with no finite poles or zeros over $U$. For each removable row $K_{m_i}\subseteq F$, so $h_*K_{m_i}\subseteq w_0R\subseteq V$. Thus $|m_i|\ge r$ except at most $\ell-1$ rows, where $\ell=\dim_K V$.

If $j$ removable rows have weight exactly $r$, degree counting gives
\[
 (r+1)s-j-r(\ell-1)\le p\,a_s(V)\le pn_0+rs+r(p-1).
\]
Hence $j\ge s-C$, with $C=pn_0+r(p-1)+r(\ell-1)$. For
$s>C+(p-1)\binom{N+r-1}{r}$, there are $p$ identical removable rows of weight $r$. Move these targets to the $p$ different points of $\iz$. Equation \eqref{eq:bal} lowers every pole budget by $r$. The remaining $s-p$ targets were arbitrary, so $a_{s-p}(V)\le a_s(V)-r$. Conversely one such removable row can place $p$ fresh targets with the same increase $r$. This gives $a_{s+p}(V)\le a_s(V)+r$. Applying the first inequality at $s+p$ proves the claim.
\end{proof}

\begin{example}
Take $X=\PP^1_z$, $t=1/(z^p-1)$ and $V=\C(z)$ over $K=\C(t)$, excluding branch values, $0$ and infinity. Any $s$ targets are realized by choosing one finite lift per target and allowing a common pole budget $\lceil s/p\rceil$ at the $p$ points over infinity. A rational function with precisely these zeros and $s$ poles distributed within the budget exists on the sphere. Degree counting proves equality. Thus every positive integer can occur as a minimal period of first differences.
\end{example}

\section{Which polynomials realize a moving collision?}\label{sec:two}
We first treat the doubly transitive case, in which every unordered pair is accessible. It also provides a short proof of the multi-target part of Theorem~\ref{th:morse}. We use $G$ for the monodromy group of $f$ acting on the $d$ roots of $f(x)=t$.

\subsection{Divided differences}
Assume $d\ge3$ and $G$ doubly transitive. Let $K=\C(t)$ and let $L=K(x+y,xy)$ be the field of an unordered pair. Then $[L:K]=\binom d2$. Let $Y$ be the associated smooth compact curve. The observed functions
\[
 \Phi_g(x,y)=\frac{g(x)-g(y)}{x-y}
\]
have no finite poles. At infinity they have a fixed pole allowance for any given degree bound. For instance, $n$ times the largest ramification index at infinity suffices for degree at most $n$. On a regular fiber their zeros and orders agree with those of the differences. The polynomial kernel is $\C[f]$. Indeed, writing $g=\sum_{j=0}^{d-1}x^j A_j(f)$ and evaluating on a general fiber proves this by interpolation.

\begin{lemma}\label{lem:quad}
Let $W$ be the $K$-span of $\Phi_{x^j}$, $1\le j<d$, in $L$. Multiplication induces an isomorphism $\Sym_K^2 W\to L$.
\end{lemma}
\begin{proof}
Extend scalars to the splitting field. The coordinates of $L$ are indexed by unordered pairs, and the vectors in $W$ are
$\big((v_i-v_j)/(x_i-x_j)\big)_{i<j}$, with $v$ arbitrary modulo constants by interpolation. Their dimension is $d-1$. After rescaling the output rows by $(x_i-x_j)^2$, the dual map sends the coordinate functionals to $(v_i-v_j)^2$. Setting $v_d=0$ gives all squares and then all mixed terms. Both dimensions are $\binom d2$.
\end{proof}

\begin{proposition}\label{prop:twotrans}
Suppose $G$ is doubly transitive and $d\ge3$. Put $b_f=a_1$. Then $2\le b_f\le d-1$ and $a_s=d(s-1)+b_f$ for $s\ge1$. For general targets, every minimizer modulo $\C[f]$ is a minimizer for one of the singletons multiplied by $\prod_{\beta\in S\setminus\{\alpha\}}(f-\beta)$, where $\alpha$ is that singleton.
\end{proposition}
\begin{proof}
The upper bound $b_f\le d-1$ follows from \eqref{eq:minimizers} with one height. Away from $f(a)$, the observable restricts to a nonconstant fractional linear function in $x$ on each fiber. In the fiber of $f(a)$ the $d-1$ roots other than $a$ agree. Degree one cannot give a collision. Multiplication by $f-\beta$ adds an arbitrary new height.

For the reverse inequality, apply Lemma~\ref{lem:alloc} to divided differences in the proposed budget. Call a target uneven if the allocated orders on its unordered pairs are not all equal. Consider an allocation working everywhere. If two targets are uneven, move each to a new regular height independently. The four choices give functions $w_{00},w_{10},w_{01},w_{11}$ in $W$. Their divisors imply
\[
 w_{00}w_{11}=\lambda w_{10}w_{01},\qquad \lambda\in\C^\times .
\]
By Lemma~\ref{lem:quad} the same holds in the symmetric algebra. Unique factorization of linear factors implies that $w_{00}/w_{10}$ or $w_{00}/w_{01}$ belongs to $K$. This is impossible, since each ratio has unequal orders on a regular fiber. Thus at most one target is uneven.

If all pairs have positive order at $\beta$, then $g$ is constant on $f^{-1}(\beta)$, and $g=c+(f-\beta)g_1$. This removes one order on every pair there. Iterate at each target until the minimum order is zero. If none were uneven, the initial degree was at least $ds+1$. Otherwise the remainder realizes just the uneven target. For general heights this costs $b_f$ by Lemma~\ref{lem:alloc}. Therefore the initial degree is at least $d(s-1)+b_f$, and equality gives the stated factorization.
\end{proof}

For $d=3,4$ one has $b_f=2$ under double transitivity. Indeed, use $g=x^2-u x$ for $u$ the sum of the chosen pair. In a cubic the third root is determined by this sum. In a depressed monic quartic $x^4+px^2+qx+c$ we have $q\ne0$ by primitivity. For distinct roots $x,y$ in the same fiber, $u=x+y$ and $v=xy$ satisfy $u^3-2uv+pu+q=0$. Thus $u$ determines $v$ and hence the pair. This also follows for the height count from \cite[Theorem 6.5]{BMNP}. Each singleton has $\binom d2$ minimal classes, giving $3s$ or $6s$ classes for a general $s$-tuple. For $d=2$, completing the square and retaining the odd part gives $a_s=2s+1$ directly.

\subsection{A differential on the ordered pair curve}
We now prove Theorem~\ref{th:morse}. For Morse $f$, the monodromy is $S_d$: it is transitive by connectedness and generated by the transpositions at the finite critical values. The edges of these transpositions form a connected graph. By Proposition~\ref{prop:twotrans} we need only classify general singletons up to degree $d-1$.

Use the smooth projective plane curve $C$ of degree $d-1$ defined by
\[
 R(x,y)=\frac{f(x)-f(y)}{x-y}=0.
\]
Off the diagonal, an affine singularity would require distinct critical points with the same value. On the diagonal the partial derivatives are $f''(x)/2$, nonzero at these points. At infinity the highest homogeneous part has $d-1$ distinct directions, all transverse to the line at infinity. Thus $C$ is smooth, and it is connected by transitivity on ordered pairs. At each point at infinity, $x,y,x-y$ have simple poles.

Fix a singleton allocation in degree at most $d-1$ on $C$ that works everywhere, using $\Phi_g$ with a pole budget $d-2$ at each point at infinity. For the moving target $\alpha$, let $m_{ij}=m_{ji}$ denote the vanishing order at $(x_i,x_j)$ in its fiber. At least one is positive. All other orders in the allocation are fixed.

Choose a local holomorphic representative $\Phi_\alpha$ and set
\[
 \omega=\frac{(x-y)\dd x}{R_y(x,y)} .
\]
This differential is holomorphic. On affine charts use $\dd x/R_y=-\dd y/R_x$. At infinity its order is $d-5$, since $R_y$ has a pole of order $d-2$. This is the use of $d\ge5$. In $(\partial_\alpha\Phi_\alpha/\Phi_\alpha)\omega$ the derivative is taken at a fixed point of $C$. The fixed divisor contributes no poles. Near a moving point the factor $(t-\alpha)^{m_{ij}}$ gives residue $-m_{ij}(\omega/\dd t)(x_i,x_j)$. Summing residues gives
\begin{equation}\label{eq:res}
 \sum_{i<j}m_{ij}B_{ij}=0,\qquad
 B_{ij}=\frac{(x_i-x_j)^2}{f'(x_i)f'(x_j)} .
\end{equation}
This holds for every permutation of the roots, since the allocation works on the whole space of ordered fibers.

The edge array $B$ is nonzero and has zero row sums. Indeed $\sum_j P(x_j)/f'(x_j)=0$ if $\deg P\le d-2$, by interpolation. Apply this to $P(z)=(x_i-z)^2$. For completeness, a symmetric edge array $M$ satisfies
\[
 M_{ik}-M_{il}-M_{jk}+M_{jl}=0
 \quad\text{for all distinct }i,j,k,l
\]
if and only if $M_{ij}=a_i+a_j$. To see this, $M_{ik}-M_{jk}$ is independent of $k$ and the resulting differences satisfy the additive cocycle identity by using a fourth index. Subtracting row potentials and using symmetry gives the claim. A nonzero additive array cannot have zero row sums. Thus $B$ has a nonzero four-point difference. Apply $(1-(ij))(1-(kl))$ to $B$ at these indices. This produces a scalar multiple of the array with entries $1,-1,-1,1$ on the four edges and zero elsewhere. By \eqref{eq:res} and its permutations, every four-point difference of $m$ vanishes. Consequently $m_{ij}=a_i+a_j$ for real $a_i$.

In each triangle the three oriented differences of the $g$-values sum to zero. The minimum of their orders must occur at least twice. It follows that the two largest of any three $a_i$ agree. Thus all $a_i$ except possibly one are equal and the exceptional value can only be smaller. If all orders are positive, their sum on ordered pairs is at least $d(d-1)$, exceeding the budget $(d-1)(d-2)$. The only remaining pattern has one exceptional root $a$, with zero orders on edges incident to $a$ and a common positive order on all other edges. The latter edges already occupy $(d-1)(d-2)$ ordered positions. Every one of those orders is therefore one, all remaining allowances are exhausted, and the degree is exactly $d-1$.

For that root $a$ the difference quotient of $(f(x)-\alpha)/(x-a)$ gives precisely this pattern. The divisor determines its line. There are $d$ choices for $a$ and, in the multi-target problem, $s$ choices for the uneven height. This proves Theorem~\ref{th:morse}.\hfill$\square$

\section{Reduction to a connected orbit graph}\label{sec:graph}
We turn to arbitrary $f$. We use the orbit graph and component reduction of Christopher and Marde\v{s}i\'c \cite[Section 4.2]{CM}. In a reference fiber put an undirected edge between the endpoints of each continued pair. This graph may be disconnected. The component containing the original pair is exactly its smallest monodromy block. Indeed, any invariant partition placing the pair together must keep every edge within one part. The components themselves give such a partition.

\subsection{Blocks and factors}
We recall the block correspondence, including a proof to specify the convention for block sizes. The monodromy has a full cycle from infinity. Number the roots in its cyclic order. Each invariant partition consists of residue classes modulo a divisor, since the class of zero is a subgroup for addition. In a block of size $b$, form the product of the $b$ roots. The stabilizer of any one of them, say $x$, fixes this product, so it belongs to $\C(x)$. It has no finite pole. At infinity every root grows as a nonzero constant times $x$, hence the product is a polynomial $P(x)$ of degree $b$. The same $P$ works on each block by transitivity. Two different blocks cannot give the same value on a general fiber by the degree bound.

Expanding a polynomial over $\C[P]$ in the basis $1,x,\ldots,x^{b-1}$ shows that it is constant on the blocks precisely when it belongs to $\C[P]$. In particular, $f=A\circ P$, and another right factor for the same blocks differs by an affine map on the left. Conversely a factorization gives an invariant partition by equality of the inner values. This proves \eqref{eq:block}.

Work now over $u=P(x_0)=P(y_0)$, with $t=A(u)$. The action induced on the component by its stabilizer is exactly the monodromy $G$ of $P$. A loop returning the component lifts through $A$ to a loop at $u$. Conversely, generators at the $P$ level can be chosen to avoid the extra finite set $A^{-1}(\cv(f))$, apart from the critical values of $P$ already removed. Their projections through $A$ are admissible loops. Hence the orbit graph of $P$ on the $b$ roots is connected. A regular final height is tested on all $u$ above it, since each such $u$ can be reached by a path avoiding the excluded set.

\subsection{The observation field}
Let $\pi:Y\to\PP^1_u$ be the smooth connected curve of ordered roots of $P(x)=u$ for the chosen ordering. Its field is the splitting field $L$ over $K=\C(u)$. The map to the final height is $\tau=A\circ\pi$. The number of points at infinity is $|G|/b$ and every root $z_i$ has a simple pole at each of them. Write $i_0,j_0$ for our two root indices and
\[
 V=\{g(z_{i_0})-g(z_{j_0}):g\in\C(x)\}\subset L .
\]
This is a $K$-space. Index rows by $\gamma\in G$ and put
\[
 (Mv)_\gamma=v_{\gamma i_0}-v_{\gamma j_0}.
\]
The graph is connected, so $\ker M$ consists of constants. Under scalar extension
\[
 L\otimes_K L\simeq\prod_{\gamma\in G}L,\qquad
 a\otimes w\longmapsto(a\,\gamma w)_\gamma ,
\]
the extension of $V$ is the image of $M$ by interpolation on the $b$ roots. In particular $\dim_K V=b-1$.

\begin{lemma}\label{lem:cost}
The intersection $V\cap\mathcal L(nD_\infty)$ consists exactly of the observations of polynomials of degree at most $n$.
\end{lemma}
\begin{proof}
The assertion about a polynomial input follows from the root poles. Conversely, given $w$ in the intersection, its conjugates form $Mv$ with $v_i=g(z_i)$ for some rational $g$. Replace $v$ by its unique representative of sum zero. This representative is a constant linear combination of the rows $Mv$, so its entries have no finite poles and have poles at most $n$ at every point at infinity. It is equivariant under $G$. Each entry is therefore fixed by its root stabilizer and equals $\wt g(z_i)$ for a single rational function $\wt g$. Since $z_i$ takes every value, $\wt g$ has no finite pole. Since $z_i$ has simple poles at infinity, $\deg\wt g\le n$.
\end{proof}

\section{The restriction on intermediate fields}\label{sec:color}
The next lemma is the main group-theoretic step. A field $F$ between $K$ and $L$ will be relevant when $wF\subseteq V$ for some $w\ne0$. Write
\[
 V[F]=\{w\in L:wF\subseteq V\},\quad
 J=\Gal(L/F),\quad m=[F:K].
\]
For elements of $G$ we use the left action on functions and the corresponding action on points by inverse pullback.

\begin{lemma}[Restriction on fields]\label{lem:fields}
Assume $V[F]\ne0$. The group $J$ is transitive on $\iz$, and $m\mid b$. If $m>1$, there is a $Q\in\mQ$ divisible by $m$, $Q>m$, and a factorization $P=B\circ h$ occurring in the definition of $\mQ$ such that
\begin{enumerate}
 \item $\dim_K V[F]\le Q-1$,
 \item every polynomial $g$ whose observation belongs to $V[F]$ factors through $h$, of degree $b/Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Cosets and potentials.}
Under scalar extension, $F$ corresponds to arrays constant on the left cosets $\gamma J$, by inclusion and dimension. If $0\ne w\in V[F]$, the array of conjugates of $w$ can therefore be truncated to any coset and still lies in the image of $M$. Every entry of the original array is nonzero. In particular, equal or opposite incidence rows must belong to the same coset. Each undirected edge has a well-defined color in $G/J$, and the action of $G$ respects the colors.

For each color $D$ let $\bb_D$ be the rational subspace of sum-zero potentials $v\in\Q^b$ such that $Mv$ vanishes outside $D$. It is nonzero since these rational equations have a nonzero solution after scalar extension. The sum
\[
 \bb=\bigoplus_{D\in G/J}\bb_D
\]
is direct by disjoint supports and injectivity on sum-zero potentials. It is $G$-invariant. Its edge image is closed, after extension of scalars, under arbitrary coordinatewise scaling by colors.

\emph{The full cycle.}
Let $T$ generate inertia at infinity and identify the roots with $\Z/b\Z$ so that $T$ adds one. We use the rational invariant-subspace theorem of Pakovich and Muzychuk \cite[Theorem 3.1]{PM}. In its notation, a divisor $q\mid b$ is admissible when the residue partition modulo $q$ is $G$-invariant. These divisors form a lattice under gcd and lcm, by taking equivalence closure of unions and intersection of equivalences. For admissible $q$, write $V_q$ for the $q$-periodic vectors and put
\[
 U_q=V_q\cap\bigcap_{\substack{e\mid q,\ e<q\\e\ \mathrm{admissible}}}V_e^\perp .
\]
Every rational invariant subspace is the orthogonal sum of some $U_q$. For every $U_q$ in $\bb$ we have $q>1$, and $v_i=\xi_q^i$ with $\xi_q=\exp(2\pi\ii/q)$ belongs to its complexification. This follows by summing a geometric progression on each proper divisor block. Moreover $Mv$ is nonzero on \emph{every} edge. If an edge had both endpoints in a common $q$-block, this would hold throughout its orbit, contradicting injectivity.

Group the summands $\bb_D$ by the orbits of $T$ on the colors. These groups of summands are $T$-invariant. Since $T$ has simple spectrum, the eigenvector $v$ belongs to one of them. The full support of $Mv$ forces that orbit to contain every color. Thus $G=\langle T\rangle J=J\langle T\rangle$, $m\mid b$ and $J$ is transitive on $\iz\simeq G/\langle T\rangle$.

\emph{Two frequencies.}
Assume $m>1$. Label the colors by $\Z/m\Z$, with $T$ again adding one. Let $a$ range over all steps in the orbit graph, including their negatives. The edge from $i$ to $i+a$ has color $i+b_a\bmod m$, with $b_{-a}=b_a-a\bmod m$. Fix a $q$ occurring in $\bb$ and abbreviate $\xi=\xi_q$, $\omega=\exp(2\pi\ii/m)$. Multiply each edge difference of $v$ by $\omega^{j\cdot\mathrm{color}}$. The result is again in $M\bb_{\C}$. Equivariance and uniqueness of the sum-zero potential show that the new potential is $C_j(\xi\omega^j)^i$ for some $C_j\ne0$. In particular $\xi\omega^j\ne1$. Evaluation at the edge $(0,a)$ gives
\begin{equation}\label{eq:fourier}
  \frac1{C_j}=
 \frac{\omega^{-jb_a}-\xi^a\omega^{j(a-b_a)}}{1-\xi^a}
 \qquad (j\in\Z/m\Z).
\end{equation}
For fixed $q$, the right hand side is independent of $a$.

Let $q_0$ be the largest index occurring in $\bb$. Then $m\mid q_0$. Indeed, for $D=\lcm(q_0,m)$ some $\xi_{q_0}\omega^j$ has exact order $D$. Choose $j$ so that $D/q_0+jD/m$ is prime to $D$, avoiding one residue at each prime where necessary. A character of order $D$ in $\bb$ belongs to $V_{q'}$ for some occurring $q'$, so $D\mid q'$ and $D=q_0$. Also $q_0>m$ since no shifted character is trivial.

If any step is divisible by $m$, the right hand side of \eqref{eq:fourier} has only one frequency for that step. By independence of the characters, this must hold for every step, contradicting connectedness. Thus the two frequencies are distinct. For $q=q_0$ their unordered pair is the same for every step. Reversing the step exchanges their order. Choose each orientation so that the frequencies are in a fixed order. Then both $b_a\bmod m$ and $a\bmod m$ are independent of the oriented step. In particular $\omega^a$ is fixed and different from one.

For every other occurring $q$, take $j=1$ in \eqref{eq:fourier}. Since $u\mapsto(1-u\omega^a)/(1-u)$ is injective, all chosen steps agree modulo $q$ as well. Let $Q$ be the lcm of all the occurring indices. It is admissible and divisible by $m$, with $Q>m$. All steps modulo $Q$ are a fixed pair of opposites. By connectedness the resulting graph is a single polygon of length $Q$. The corresponding decomposition $P=B\circ h$ has $\deg B=Q$, $\deg h=b/Q$.

\emph{The outer polynomial.}
The group induced on the $Q$ blocks is the monodromy of $B$. Its generators may be represented by paths avoiding the additional critical values of $P$. This group preserves the polygon. Therefore $B$ is affinely equivalent to $x^Q$ or $T_Q$ by the classical cyclic and dihedral classification \cite[Lemma 3.6]{ZM}. To recall the argument, the sum of finite permutation indices is $Q-1$. A nontrivial rotation contributes at least $Q/2$, a reflection at least $(Q-2)/2$. The number of reflections is even, since the permutation at infinity is a full rotation. With no reflections there is one totally ramified finite point. Otherwise, since $Q\ge4$, there are exactly two reflections and no other finite generators. Normalize their critical values to $\pm1$. All critical points are simple, so $B^2-1$ has $Q-1$ double roots and two simple roots. Sending the latter to $\pm1$ gives
\[
 (x^2-1)(B')^2=Q^2(B^2-1).
\]
Differentiating gives the Chebyshev equation. Its polynomial solution of degree $Q$ is unique up to scale by comparing leading terms, and the displayed identity fixes the scale up to sign.

\emph{Descent of all the observations.}
The conjugate array of each element of $V[F]$ lies in $M\bb_L$, by truncation to individual colors. This latter space has dimension at most $Q-1$ since all its potentials have period $Q$ and sum zero. Extending scalars thus gives $\dim_K V[F]\le Q-1$. For polynomial $g$ realizing such an element, its value vector differs from a $Q$-periodic potential only by a constant vector. Hence $g$ is constant on every $h$-block. The polynomial division argument of Section~\ref{sec:graph} gives $g\in\C[h]$.
\end{proof}

\section{Proof of the cost formula}
First, $a_s\ge s+1$. Indeed the projective space of nonzero observations in degree at most $n$ has dimension at most $n-1$, since constants are in the kernel. Over each observation there are only finitely many choices of $s$ distinct zeros. The incidence set of an observation with $s$ labelled zeros is constructible with finite fibers over this projective space. Covering an $s$-dimensional set of height tuples therefore requires $n-1\ge s$. The same argument gives a bound $j+1$ on the degree of a free polynomial $D$ if $g=D\circ h$ with fixed $h$ must realize arbitrary $j$-tuples.

\subsection{Upper bounds}\label{sec:upper}
A target $\alpha$ can always be added to a given solution by multiplying $g$ by $P-\beta$, where $A(\beta)=\alpha$. On an orbit edge the two $P$-values coincide, and any chosen $\beta$ can be reached. Hence $a_{s+1}\le a_s+b$.

For $Q\in\mQ$ write $P=B\circ h$, absorbing the two affine changes into $A$ and $h$. The projection of the connected orbit graph to the $Q$ roots is connected. All edges project to pairs separated by a step $j$ relatively prime to $Q$ in cyclic order. Indeed the monodromy of $B$ acts by rotations and possibly reflections, and a non-coprime step would disconnect the projection. Every projected edge in that orbit is available by the path argument of Section~\ref{sec:graph}.

Let $e>1$ divide $Q$, choose $\beta_i$ over the prescribed $\alpha_i$, and set $j_0=\min(s,e-2)$. We claim that
\begin{equation}\label{eq:construct}
 a_s\le\frac bQ\big(1+s+(e-1)(s-e+2)_+\big).
\end{equation}
For $B=x^Q$ let the pair be $v,\xi v$, where $\xi$ is a primitive $Q$th root. Choose $\nu_i^Q=\beta_i$ for $i\le j_0$ and $\lambda_i^{Q/e}=\beta_i$ for $i>j_0$. Solve
\[
 D(v)-D(\xi v)=v\prod_{i\le j_0}(v-\nu_i)
                         \prod_{i>j_0}(v^e-\lambda_i).
\]
All exponents on the right are nonzero modulo $e$. Dividing each coefficient of degree $a$ by $1-\xi^a$ gives $D$.

For $B=T_Q$ put $\phi=\pi j/Q$. Write the two roots as $X=\cos(\theta-\phi)$ and $Y=\cos(\theta+\phi)$, so $B(X)=B(Y)=(-1)^j\cos Q\theta$. This parametrization follows at once by using $v=\exp(\ii\theta)$ and the two reciprocal solutions of $v^Q+v^{-Q}=2(-1)^j B(X)$. Choose
\[
 T_Q(\nu_i)=(-1)^j\beta_i\quad(i\le j_0),\qquad
 T_{Q/e}(\lambda_i)=(-1)^j\beta_i\quad(i>j_0).
\]
Now prescribe
\[
 D(X)-D(Y)=2\sin\theta\prod_{i\le j_0}(\cos\theta-\nu_i)
                           \prod_{i>j_0}(\cos(e\theta)-\lambda_i).
\]
The first factors, through $i=j_0$, use sine frequencies between $1$ and $j_0+1$. The remaining factors shift them by multiples of $e$, so none is divisible by $e$. The identity $T_a(X)-T_a(Y)=2\sin(a\theta)\sin(a\phi)$ gives $D$ term by term.

In both constructions the auxiliary leading factor, $v$ or $\sin\theta$, has no zero on an admissible edge. Each chosen root produces an available pair, and every zero of the difference maps to one of the prescribed heights. Taking $g=D\circ h$ proves \eqref{eq:construct}. The construction also works for a prime $Q$ with $e=Q$, including $Q=2$ by the power case. Taking $e=p_Q$ gives the second type of upper bound in \eqref{eq:main}.

\subsection{Lower bounds}
Fix $s\ge b-2$. Apply Lemmas~\ref{lem:alloc} and~\ref{lem:field} with $Y,\tau,K,L,V$ as in Section~\ref{sec:graph}, at the optimal budget $a_s$. The excluded heights are $\cv(f)$ and infinity. Note the different roles of $t$ and $u$. A single final target can have allocated zeros in several fibers over $u$. All ratios act on $Y$, and spans are taken over $K=\C(u)$. Since $w_0 R\subset V[F]$ the hypotheses of Lemma~\ref{lem:fields} hold. Let $j$ count the non-removable rows.

For any removable row $i$ take a labelled point $Q_\infty$ over infinity. The divisor $D_i(Q_\infty)-D_i(P_i^0)$ is $J$-invariant, since its defining function lies in $F$. Its positive and negative parts are disjoint and separately invariant. By Lemma~\ref{lem:fields}, $D_i(Q_\infty)$ is uniform on $\iz$. The other part is supported on unramified fibers for $\pi$, where $J$ acts freely. Thus moving this row to infinity saves at least
\begin{equation}\label{eq:save}
 \frac{|J|}{|\iz|}=\frac{|G|/m}{|G|/b}=\frac bm
\end{equation}
orders at every infinity. This works starting at any admissible configuration. After arbitrary removals the surviving targets are freely specifiable, by filling the removed positions temporarily with any other distinct regular values.

If $m=1$, then $j\le b-2$. Remove $s-b+2$ rows, retaining all non-removable rows. Lemma~\ref{lem:cost} and \eqref{eq:save} give $a_s\ge a_{b-2}+b(s-b+2)$.

If $m>1$, take $Q$ and $h$ from Lemma~\ref{lem:fields} and set $e=Q/m\ge2$. Then
\[
 j\le\dim_F R-1\le\left\lfloor\frac{Q-1}{m}\right\rfloor-1=e-2 .
\]
Remove all $s-j$ removable rows. The remaining solutions are in $V[F]$ and therefore factor through $h$. The dimension bound at the start of this section gives a residual cost of at least $(b/Q)(j+1)$. This also holds for $j=0$ since a nonzero observation needs a nonconstant polynomial. We obtain
\[
 a_s\ \ge\ \frac bm(s-j)+\frac bQ(j+1)
       \ \ge\ \frac bQ\, L_e(s).
\]
The last inequality uses $j\le e-2$. The function $e\mapsto L_e(s)$ is concave. For $p_Q\le e\le Q$ it is bounded below by the smaller endpoint value. At $e=Q$, \eqref{eq:construct} at $s=b-2$ gives
\[
 \frac bQ L_Q(s)\ge a_{b-2}+b(s-b+2)
\]
because both sides have slope $b$. At $e=p_Q$ we obtain the corresponding candidate in \eqref{eq:main}. This proves \eqref{eq:main} in all cases.

\subsection{Which line is eventually attained?}
After division by $b$, a composite candidate is $(s+3-p_Q-1/p_Q)/u$ with $u=Q/p_Q\ge p_Q$. For $u_1>u_2$ and $s\ge b-2$, putting $p_i=p_{Q_i}$, we have
\begin{align*}
 (u_1-u_2)(s+3-p_2-1/p_2)
 &\ge b+1-p_2-1/p_2\\
 &> b-2u_2 \ \ge\ u_2(p_2+1/p_2-p_1-1/p_1).
\end{align*}
Thus the choice $Q_*$ in Theorem~\ref{th:main} gives the minimum among the composite candidates throughout this range. When such a candidate exists, $b\ge4$ and its slope and intercept are at most $b/2$ and $b/4$, respectively. For $s\ge2b-5$ we have
\[
 a_{b-2}+b(s-b+2)\ge b-1+b(s-b+2)\ge bs/2+b/4.
\]
This proves Theorem~\ref{th:main}.

For a power or Chebyshev polynomial $P$ up to affine equivalence, take $e=Q=b$ in \eqref{eq:construct}. The dimension lower bound is sharp for $s\le b-2$, giving $a_s=s+1$ there. In particular $a_{b-2}=b-1$. When $b$ is composite, $Q_*=b$ since $p_Q\ge p_b$ for each divisor $Q>1$ of $b$. For $b$ prime there is no composite candidate. Equation \eqref{eq:main} now gives Corollary~\ref{cor:pure}.\hfill$\square$

\section{An actual period in degree four}\label{sec:q4}
The eventual integrality of the slope is special to the simple-cycle theorem. Take $f=x^4+px^2+qx+c$ with $q\ne0$ and group $S_4$, for example $f=x^4+x$. Replace the observed difference by
\[
 I=g(x_1)+g(x_2)-g(x_3)-g(x_4),\qquad f(x_i)=t .
\]
Write $u=x_1+x_2$, $v=x_1x_2$ and $w=x_3x_4$. The two quadratic factors give $v+w=u^2+p$, $u(v-w)=q$, $vw=c-t$. In particular $u\ne0$ and
\begin{equation}\label{eq:quart}
 t=c+\frac{q^2}{4u^2}-\frac{(u^2+p)^2}{4}.
\end{equation}
The sum $u$ determines the unordered pair. Exactly six different sums occur at a regular height, and opposite sums correspond to complementary pairs. Thus $z=u^2$ has exactly three nonzero lifts per regular height.

Write $g(x)=D_0(f(x))+\sum_{j=1}^3 x^j D_j(f(x))$. Direct calculation gives
\[
 I=2u D_1(t)-2q u^{-1}D_2(t)-(u^3+3pu)D_3(t).
\]
Thus $I$ is an odd Laurent polynomial in $u$. At infinity and zero its pole orders are at most $n$ and $\lfloor n/2\rfloor$, respectively, for $\deg g\le n$, by \eqref{eq:quart} and growth of the four roots. Consequently
\[
 I\in u\spn_{\C}\{z^j:-\lfloor(n+2)/4\rfloor\le j\le\lfloor(n-1)/2\rfloor\}.
\]
This space has dimension $n-\lfloor n/4\rfloor$, exactly the dimension of polynomials of degree at most $n$ modulo $\C[f]$. The kernel is $\C[f]$, since permuting the four roots and subtracting forces all $g$-values to agree for any identically vanishing observation. The displayed inclusion is therefore onto.

After removal of a Laurent monomial, the possible observations are precisely the polynomials in $z$ of degree at most $n-\lfloor n/4\rfloor-1$. Choosing one lift for each desired height now proves, for \emph{every} target tuple,
\[
 c(S)=\left\lfloor\frac{4s}{3}\right\rfloor+1 .
\]
There are exactly $3^s$ minimum-degree classes modulo scaling and $\C[f]$. At this budget no additional root or multiplicity can be accommodated. As a check, take $p=c=0$, $q=1$, and
\[
 g=x(41/2-2f)+x^2(30-60f)-19x^3 .
\]
Then $I/u=z^{-2}(z-1)(z-2)(z-3)(z-5)$. The four heights obtained from \eqref{eq:quart} are $0$, $-7/8$, $-13/6$ and $-31/5$. The critical values satisfy $t^3=-27/256$, so all four are regular. The minimum degree is six.

\subsection*{A change of coefficient field}
For adjacent branches of $f=x^d$ the field of the designing coefficients also affects the answer. Suppose $g\in\Q[x]$ and the targets are distinct nonzero rationals. The worst cost is then exactly $ds+1$, even if an arbitrary integral zero-cycle can be selected. For the lower bound take distinct prime targets $p_i$ not dividing $d$. Let $\zeta$ be a primitive $d$th root of unity. The observation in the coordinate $v^d=t$ is a polynomial over $\Q(\zeta)$ vanishing at zero. To meet $p_i$, it must be divisible by $v^d-p_i$. Indeed, $p_i$ is unramified in $\Q(\zeta)$ since $X^d-1$ is squarefree modulo $p_i$. At a prime above $p_i$ the polynomial is Eisenstein. The factors are coprime, giving the claimed lower bound. The construction in the introduction is rational and gives equality.

For example, take targets $5,7,11$ with $f=x^6$. Over algebraic numbers the observation $v(v-a)(v-b)(v-c)$, with $a^6=5$, $b^6=7$, $c^6=11$, can be inverted coefficient by coefficient for an adjacent simple cycle, as in Section~\ref{sec:upper}. Degree four suffices and is necessary. Over the rationals the cost is nineteen.
\clearpage
\section{Effective scope and remaining questions}
For algebraic input data, the small value $a_{b-2}$ left in Theorem~\ref{th:main} is computable by finite algebraic tests. To clarify this statement, fix an ordering of the roots at one regular algebraic value. A linear combination of them with integer coefficients can be chosen to separate the finitely many orderings at that value. Form the monic polynomial whose roots are these combinations over all orderings, and factor it over $\overline{\Q}(t)$. The irreducible factor attached to the chosen value identifies the connected ordered cover and the permutations in the chosen orbit, by continuation of the roots of an irreducible polynomial. The graph determines $b$. Decompositions with prescribed degree and either outer form reduce to finite coefficient equations.

For a fixed degree budget compute the allocation conditions of Lemma~\ref{lem:alloc}. At a regular height, jets are found by iterating $(f')^{-1}\partial_x$ on each root. At a critical point $\xi$ of local degree $e$, invert the series $(f(x)-f(\xi))^{1/e}$ using its nonzero linear term, and use reciprocal coordinates at infinity. The finitely many orderings of the series can be assigned to their irreducible factor by excluding the other factors as soon as a nonzero coefficient appears. Inertia orbits of these orderings give the points of the normalization. Only finite jets are needed for each allocation. Linear dependence of the observation functions themselves can be tested in the function field or by jets beyond the total pole bound. The required condition is that at least one allocation work identically on the labelled parameter space. The bound $a_{b-2}\le 1+b(b-2)$ from multiplication by $P-\beta$ completes a finite procedure. Its size may be prohibitive.

The results concern the union of regular zero heights over a fixed orbit. They do not give a zero count on one real inverse branch, nor do they address the planar Hilbert problem. Among the remaining questions are an intrinsic formula for $a_{b-2}$ in the absence of a composite power or Chebyshev outer factor, and a description of the exceptional target strata for fixed non-Morse phases.

\paragraph{Use of AI.}
OpenAI Codex assisted with mathematical development, preparation of
the manuscript, and computational checks. The general results rely
on the proofs in the text.


\begin{thebibliography}{99}
\small
\bibitem{BMNP}
J.~L. Bravo, P. Marde\v{s}i\'c, D. Novikov and J. Pontigo-Herrera,
\href{https://doi.org/10.1016/j.bulsci.2025.103634}{Infinitesimal and tangential 16-th Hilbert problem on zero-cycles},
\emph{Bull. Sci. Math.} \textbf{202} (2025), 103634.
Numbering follows \href{https://arxiv.org/abs/2312.03081}{arXiv:2312.03081}.

\bibitem{CM}
C. Christopher and P. Marde\v{s}i\'c,
\href{https://arxiv.org/abs/0803.2110}{Monodromy and tangential center problems},
arXiv:0803.2110, Sections 4.1--4.2.

\bibitem{GM}
L. Gavrilov and H. Movasati,
\href{https://doi.org/10.1016/j.bulsci.2006.04.003}{The infinitesimal 16th Hilbert problem in dimension zero},
\emph{Bull. Sci. Math.} \textbf{131} (2007), 242--257.

\bibitem{HLX}
X.-D. Hou, K.~H. Leung and Q. Xiang,
\href{https://doi.org/10.1006/jnth.2002.2793}{A generalization of an addition theorem of Kneser},
\emph{J. Number Theory} \textbf{97} (2002), 1--9.

\bibitem{PM}
F. Pakovich and M. Muzychuk,
\href{https://doi.org/10.1112/plms/pdp010}{Solution of the polynomial moment problem},
\emph{Proc. Lond. Math. Soc.} (3) \textbf{99} (2009), 633--657.
See \href{https://arxiv.org/pdf/0710.4085\#page=13}{Theorem 3.1 of the preprint}.

\bibitem{ZM}
M.~E. Zieve and P. M\"uller,
\href{https://arxiv.org/abs/0807.3578}{On Ritt's polynomial decomposition theorems},
arXiv:0807.3578.
\end{thebibliography}
\end{document}